\documentclass[preprint,12pt,nopreprintline]{elsarticle}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{problem}[theorem]{Problem}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\E}{\mathbb{E}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\tet}{K_4^{(3)}}
\newcommand{\ind}[1]{[#1]}
\newcommand{\na}{\not\sim}
\newcommand{\inc}{\operatorname{in}}

\begin{document}
\begin{frontmatter}
\title{A sharp bound for the generalized Fon-Der-Flaass problem}
\author{Xiaohua Liu}
\ead{xiaohualiu@jhun.edu.cn}
\affiliation{organization={School of Artificial Intelligence, Jianghan University},
  city={Wuhan}, postcode={430056}, country={China}}

\begin{abstract}
In 1988 Fon-Der-Flaass described a construction that turns an oriented graph without induced directed 4-cycles into a
3-graph without a tetrahedron $\tet$. It contains the known extremal examples for Tur\'an's tetrahedron problem. Tian and Yang asked
whether the density $5/9$ is still best possible when directed 4-cycles are allowed and triples may be deleted to destroy the
tetrahedra. We prove that it is. Let $\Gamma$ be an oriented graph with $N$ vertices and $A$ arrows, and let $\cS$ be a tetrahedron-free
family of triples such that no triple of $\cS$ induces an isolated vertex or a vertex of outdegree two. Then
$|\cS|+A/2\le 5N^3/54$, with equality for Tur\'an's construction whenever $3$ divides $N$. The proof combines a five-vertex flag algebra
certificate, checked in integer arithmetic, with a weighted inequality for bipartite tournaments. It has been verified in Lean~4.
\end{abstract}
\end{frontmatter}

\section{Introduction}

Let $\tet$ denote the tetrahedron, that is, the 3-graph with four vertices and all four triples. In 1941 Tur\'an \cite{Turan} asked for the
largest number of triples in a 3-graph on $N$ vertices that contains no tetrahedron. He gave the following example. Split the vertices into three parts
$V_1,V_2,V_3$ of almost equal size. Take all triples that meet every part, and all triples with two vertices in $V_i$ and one vertex in $V_{i+1}$,
with indices modulo $3$. For $N=3m$ this gives $m^2(5m-3)/2$ triples, which is asymptotically a proportion $5/9$ of all triples. Tur\'an's conjecture
that this is optimal is still open. Upper bounds come from flag algebra computations \cite{RazborovFlag,RazborovFour}. A recent one
shows that the limiting density is below $0.5578$ \cite{Jeong}. Keevash \cite{Keevash} surveys the problem and its history.

One difficulty is that the conjectured extremal examples are numerous. Brown \cite{Brown} and Kostochka \cite{Kostochka} found
large families of them. Fon-Der-Flaass \cite{FDF} gave a common description in terms of oriented graphs. An \emph{oriented graph} $\Gamma$ has
at most one arrow between any two vertices and no loops. We call a triple of vertices \emph{admissible} if, in the subgraph of $\Gamma$ that it induces,
no vertex is isolated and no vertex has outdegree two. Up to isomorphism there are three admissible and four non-admissible triples; see
Figure~\ref{fig:setup}. If $\Gamma$ has no induced directed 4-cycle, then the admissible triples contain no tetrahedron.
Fon-Der-Flaass showed that the examples of Tur\'an, Brown and Kostochka all arise in this way. It was conjectured that no 3-graph of this form has density above
$5/9+o(1)$.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/setup.pdf}
\caption{(a) The three types of admissible triples. (b) The four types of triples that are not admissible. (c) All four triples of an
induced directed 4-cycle are admissible, so they form a tetrahedron. In the generalized problem at least one of them must be deleted.
(d) Tur\'an's construction. All arrows go from $V_i$ to $V_{i+1}$ and there are no arrows inside the parts.}
\label{fig:setup}
\end{figure}

Fon-Der-Flaass proved the upper bound $4/7$ for the density of his 3-graphs. Razborov \cite{RazborovFDF} improved it to $9/16$, and he proved the bound $5/9$ when
the underlying graph is complete multipartite or has density at least $2/3-\varepsilon$ for some absolute constant $\varepsilon>0$. Phan \cite{Phan} found an elementary proof of the bound $9/16$.
In 2026 several proofs of the conjecture appeared as preprints with formal proofs in Lean. Bettens \cite{Bettens} proved the asymptotic bound $5/9$, Huang \cite{Huang} determined the exact maximum for every $N$, and the case
$N=3m$ is also contained in \cite{Goldbach}.

\subsection{The generalized problem and the main result}

Tian and Yang \cite{TianYang} proposed a more general problem. They drop the condition on induced directed 4-cycles. The admissible triples may then contain
tetrahedra, and one chooses a subfamily $\cS$ of the admissible triples that contains none. They asked whether the density of $\cS$ is still at most $5/9$.
They proved this when the underlying graph is complete multipartite, and when two random vertices are adjacent with probability at
most $10/21$ or at least $2/3$. They listed the general case as open. We settle it.

\begin{theorem}\label{thm:main}
Let $\Gamma$ be an oriented graph with $N$ vertices and $A$ arrows. Let $\cS$ be a family of admissible triples of $\Gamma$ that contains no tetrahedron. Then
\begin{equation}\label{eq:main}
|\cS|+\frac{A}{2}\le \frac{5N^3}{54}.
\end{equation}
\end{theorem}

The bound holds for every $N$, not only in the limit. It is attained. In Tur\'an's construction with $N=3m$ we have $|\cS|=m^2(5m-3)/2$ and $A=3m^2$, and the left side
of \eqref{eq:main} equals $5m^3/2=5N^3/54$. In particular $|\cS|\le 5N^3/54$, so the density of $\cS$ is at most $5/9+O(1/N)$. The term $A/2$ also gives an
exact result when $\Gamma$ has enough arrows.

\begin{corollary}\label{cor:exact}
Let $N=3m$ and suppose that $\Gamma$ has at least $N^2/3=3m^2$ arrows. Then $|\cS|\le m^2(5m-3)/2$, which is the number of triples in Tur\'an's construction.
\end{corollary}

\begin{proof}
By \eqref{eq:main}, $|\cS|\le \frac{5}{2}m^3-\frac{3}{2}m^2$.
\end{proof}

If $\Gamma$ has no induced directed 4-cycle, all admissible triples may be taken, and Theorem~\ref{thm:main} contains the asymptotic bound of \cite{Bettens}. It does not contain
the exact result of \cite{Huang}. Theorem~\ref{thm:main} also does not settle Tur\'an's conjecture, because a general tetrahedron-free 3-graph
need not come from an orientation.

\subsection{Outline of the proof}

We work with weighted oriented graphs and random vertices. Let $\theta$ be the amount by which the probability that two random vertices are not adjacent exceeds $1/3$.
A short count settles the case $\theta\le 0$ (Section~\ref{sec:prelim}). For $\theta>0$ the proof has four steps.

\begin{enumerate}[label=(\arabic*),leftmargin=2.2em]
\item We pass to weights that maximize the density. This gives a strong constraint at every single vertex (Section~\ref{sec:optimal}).
\item A certificate on five random vertices shows that, if the density exceeds $5/9$, then $\theta$ is at most $0.0208$ and some
partition into three parts has very few arrows inside the parts (Section~\ref{sec:cert}). The partition is read off two adjacent vertices.
The certificate records which triples belong to $\cS$, and not only the orientation.
\item The constraint at each vertex turns this into a partition in which \emph{every} vertex behaves almost as in a complete tripartite graph (Section~\ref{sec:partition}).
\item Near such a partition we prove the bound directly (Sections~\ref{sec:near}, \ref{sec:deletion} and~\ref{sec:finish}). If the parts have unequal sizes, the count alone exceeds $5/9$ by a cubic term. This
term is paid for by irregular outdegrees and by deleted triples. Lemma~\ref{lem:deletion}, an inequality for weighted bipartite tournaments, shows that they always suffice.
\end{enumerate}

The last step builds on the work of Tian and Yang \cite{TianYang}. Their compensation lemma is the case of Lemma~\ref{lem:deletion} without inner and missing pairs, with the constant $1/4$ in place of $1/3$. We follow
their two main ideas, a pivot inequality and a heavy multiset. Inner and missing pairs are needed here because the underlying graph is no longer multipartite.

The approach of combining a flag algebra computation with a stability argument is well established; see for example \cite{PST}. In our case the computation is small.
It uses five vertices and 24 squares, and it does not need to be tight.

The complete proof, including the finite check, has been verified with the proof assistant Lean~4. Section~\ref{sec:formal} explains what was checked. Section~\ref{sec:concluding} contains some open
problems.

\section{The weighted problem}\label{sec:prelim}

For vertices $x,y$ we write $x\to y$ if there is an arrow from $x$ to $y$, $x\sim y$ if they are adjacent in either direction, and $x\na y$ otherwise.
A vertex is not adjacent to itself. For a statement $P$, $\ind{P}$ is $1$ if $P$ holds and $0$ otherwise.

A \emph{weighted model} consists of a finite oriented graph on a vertex set $V$, weights $w(x)\ge 0$ with $\sum_x w(x)=1$, and a symmetric function $H:V^3\to\{0,1\}$ such that
for all $x,y,z,t\in V$, which need not be distinct:
\begin{enumerate}[label=(H\arabic*),leftmargin=3em]
\item\label{H1} if $x\to y$ and $x\to z$, then $H(x,y,z)=0$;
\item\label{H2} if $x\na y$ and $x\na z$, then $H(x,y,z)=0$;
\item\label{H3} the four values $H(x,y,z)$, $H(y,z,t)$, $H(z,t,x)$, $H(t,x,y)$ are not all equal to $1$.
\end{enumerate}
Weighted models were introduced in \cite{TianYang}. We write $\E$ for the average over independent vertices chosen with probabilities $w$. The density of the model is
$p=\E\,H(x,y,z)$.

\begin{theorem}\label{thm:weighted}
Every weighted model satisfies $p\le 5/9$.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:main} from Theorem~\ref{thm:weighted}]
Let all weights be $1/N$. Put $H(x,y,z)=1$ if $\{x,y,z\}$ is a triple of $\cS$. If exactly two of $x,y,z$ coincide, then the values are $u,u,v$ in some order, and we put $H(x,y,z)=1$ if $u\to v$. In all other cases let $H(x,y,z)=0$.

Condition \ref{H2} holds because triples of $\cS$ have no isolated vertex and because $u\na v$ gives $H(u,u,v)=0$.
For \ref{H1}, suppose $x\to y$ and $x\to z$. If $y\ne z$, then $\{x,y,z\}$ is not admissible. If $y=z$, then $H(x,y,y)=\ind{y\to x}=0$. For \ref{H3}, suppose that all four values are $1$.
If $x,y,z,t$ are distinct, they form a tetrahedron in $\cS$. Otherwise, by symmetry, we may assume $x=y$. Then $H(x,x,z)=H(x,x,t)=1$, which gives $x\to z$ and $x\to t$. So $H(x,z,t)=0$ by \ref{H1}, a contradiction.

Every triple of $\cS$ is counted in $6$ orders, and every arrow $u\to v$ is counted in the $3$ orders of $u,u,v$. So $p=(6|\cS|+3A)/N^3$, and $p\le 5/9$ is \eqref{eq:main}.
\end{proof}

The rest of the paper proves Theorem~\ref{thm:weighted}. We use the following notation. For a vertex $x$, let
\[
\alpha(x)=\sum_{y:\,x\to y}w(y),\qquad \nu(x)=\sum_{y:\,x\na y}w(y)
\]
be its out-mass and its non-adjacent mass. Further let
\begin{align*}
\theta&=\E\,\nu(x)-\tfrac13, & J&=\E\,\bigl(\tfrac13-\alpha(x)\bigr)^2,\\
\tau&=\E\,\ind{x\na y,\ x\na z,\ y\sim z}, & D&=\E\,\ind{x\to y\to z,\ x\na z}\,(1-H(x,y,z)).
\end{align*}
So $D$ measures the deleted induced paths, and $\tau$ measures how far non-adjacency is from being transitive.

\begin{lemma}\label{lem:count}
$p\le \tfrac13+\E\,\nu-\E\,\nu^2-3J-6D-2\tau$.
\end{lemma}

\begin{proof}
Fix three vertices in positions $1,2,3$. Let $i$ be the number of positions that are not adjacent to either of the others, let $i'$ be the number of these for which the other two positions are adjacent, let $o$ be the number of positions with arrows to both others, and let $\ell=1$ if the three positions
induce a path $a\to b\to c$ with $a\na c$ and $H=0$, and $\ell=0$ otherwise. We claim that
\begin{equation}\label{eq:bill}
3H+i+2i'+3o+3\ell\le 3 .
\end{equation}
This is checked for each type of triple. With no arrow, $i=3$ and the other terms vanish. With one arrow, $i=i'=1$ and $H=0$. If one position has arrows to both others, then $o=1$, $H=0$ and $i=0$. In the three admissible types
$i=o=0$, and $H+\ell\le1$.

Now average \eqref{eq:bill} over three independent vertices. The averages of $i$, $i'$, $o$ and $\ell$ are $3\,\E\nu^2$, $3\tau$, $3\,\E\alpha^2$ and $6D$. Hence $p+\E\nu^2+2\tau+3\,\E\alpha^2+6D\le1$. Since $\E\nu+2\,\E\alpha=1$,
we have $3\,\E\alpha^2=3J+2\,\E\alpha-\frac13=3J+\frac23-\E\nu$. This gives the lemma.
\end{proof}

\begin{corollary}\label{cor:dense}
If $\theta\le0$, then $p\le5/9$.
\end{corollary}

\begin{proof}
Use $\nu^2\ge\frac23\nu-\frac19$ in Lemma~\ref{lem:count}. This gives $p\le\frac49+\frac13\,\E\nu\le\frac59$.
\end{proof}

\section{Optimal weights}\label{sec:optimal}

For a vertex $v$ let $L(v)=\sum_{y,z}w(y)w(z)H(v,y,z)$ be the density of the triples through $v$.

\begin{lemma}\label{lem:opt}
For a fixed oriented graph and a fixed $H$, let $w$ be weights that maximize $p$. Then $L(v)\ge p$ for every vertex $v$ with $w(v)>0$.
\end{lemma}

\begin{proof}
A maximum exists by compactness. Let $0<s<w(v)$. If we replace $w(v)$ by $w(v)-s$ without rescaling, then the sum that defines $p$ becomes at least $p-3sL(v)$, because the terms of order $s^2$ are not negative and $H(v,v,v)=0$.
Rescaling to total weight $1$ divides by $(1-s)^3$. By maximality $p-3sL(v)\le p(1-s)^3$. Divide by $s$ and let $s\to0$.
\end{proof}

Let $C(v)=\sum_{y,z}w(y)w(z)\ind{y\na v,\ z\sim v,\ y\na z}$.

\begin{lemma}\label{lem:point}
Suppose $L(v)\ge5/9$. Then for every $\kappa>0$
\[
\bigl(\nu(v)-c\bigr)^2+2C(v)\le R^2,\qquad\text{where } c=\tfrac13-\tfrac{\kappa}{2},\quad R^2=\tfrac{\kappa}{3}+\tfrac{J}{\kappa}+\tfrac{\kappa^2}{2}.
\]
\end{lemma}

\begin{proof}
Consider the following six events for a pair $(y,z)$: $v$ has arrows to $y$ and $z$; $v$ is adjacent to neither; $y$ has arrows to $v$ and $z$; $z$ has arrows to $v$ and $y$; $v\sim z$ and $y$ is adjacent to neither $v$ nor $z$; $v\sim y$ and $z$ is adjacent to neither $v$ nor $y$.
They exclude each other, and each of them forces $H(v,y,z)=0$. So
\[
L(v)\le 1-\alpha(v)^2-\nu(v)^2-2\sum_{y\to v}w(y)\alpha(y)-2C(v).
\]
For every $y$ we have $2\bigl(\frac13-\alpha(y)\bigr)\le\kappa+\frac1\kappa\bigl(\frac13-\alpha(y)\bigr)^2$. The mass of the $y$ with $y\to v$ is $1-\alpha(v)-\nu(v)$. Therefore
\[
2\sum_{y\to v}w(y)\alpha(y)\ge\bigl(\tfrac23-\kappa\bigr)\bigl(1-\alpha(v)-\nu(v)\bigr)-\tfrac{J}{\kappa}.
\]
Since $\frac23-\kappa=2c$, we get
\[
L(v)\le 1-2c+2c^2-(\alpha(v)-c)^2-(\nu(v)-c)^2+\tfrac J\kappa-2C(v).
\]
Use $L(v)\ge\frac59$, drop $(\alpha(v)-c)^2$, and note that $\frac49-2c+2c^2=\frac\kappa3+\frac{\kappa^2}2$.
\end{proof}

\section{The five-vertex certificate}\label{sec:cert}

Let $\pi$ be a partition of $V$ into three parts, some of which may be empty. Its \emph{inner mass} is
\[
\Phi(\pi)=\E\,\ind{y\sim z,\ \text{$y$ and $z$ lie in the same part of $\pi$}}.
\]
Two vertices $c_1,c_2$ define a partition $\pi_{c_1c_2}$. Its parts are the vertices that are not adjacent to $c_1$; the vertices that are adjacent to $c_1$ but not to $c_2$; and the vertices that are adjacent to both. Let
$\overline\Phi=\E\,\ind{c_1\sim c_2}\,\Phi(\pi_{c_1c_2})$.

\begin{proposition}\label{prop:cert}
Put $\lambda=260640486/36000000$. Every weighted model satisfies
\begin{equation}\label{eq:cert}
6J+\tfrac14\theta+\overline\Phi+\lambda\bigl(p-\tfrac59\bigr)\le\tfrac{13}{2500}.
\end{equation}
\end{proposition}

\begin{proof}
Choose vertices $v_1,\dots,v_5$ independently. They define a \emph{table} $T$ on the labels $1,\dots,5$. It consists of the orientation ($i\to j$ if $v_i\to v_j$) and the set of those triples $\{i,j,k\}$ of distinct labels for which $H(v_i,v_j,v_k)=1$.
By \ref{H1}--\ref{H3}, these triples are admissible and contain no tetrahedron. We call a table with this property \emph{valid}.

\emph{Linear part.} For a table $T$ let $\Lambda(T)$ be
\begin{multline*}
6\ind{1\to2,\,1\to3}-4\ind{1\to2}+\tfrac14\ind{1\na2}+\ind{1\sim2,\ 3\sim4,\ \mathrm{cl}(3)=\mathrm{cl}(4)}\\
+\lambda\ind{123\in T}+\tfrac23-\tfrac1{12}-\tfrac59\lambda-\tfrac{13}{2500}.
\end{multline*}
Here $\mathrm{cl}(j)$ is the class of $j$ in the partition defined by the labels $1$ and $2$. Since $6J=6\,\E\alpha^2-4\,\E\alpha+\frac23$ and $\frac14\theta=\frac14\E\nu-\frac1{12}$, the average of $\Lambda(T)$ is the left side of \eqref{eq:cert} minus the right side.

\emph{Squares.} A table on the labels $1,2,3$ is called a \emph{type}. For a type $\sigma$ and a label $j\in\{4,5\}$, let $f_j$ be the table that $T$ induces on $\{1,2,3,j\}$. Let $g$ be a real function of such tables. If the vertices $v_1,v_2,v_3$ are fixed and have type $\sigma$, then $v_4$ and $v_5$ are independent, and the average of $g(f_4)g(f_5)$ is $\bigl(\E\,g(f_4)\bigr)^2\ge0$. In the same way, let
$h$ be a function of tables on a labelled root and two further labelled vertices, and apply it to $T$ on $\{1,2,3\}$ and on $\{1,4,5\}$ with root $1$. The average of the product is not negative.
The certificate consists of $19$ functions $g$, distributed over eight types as in Table~\ref{tab:types}, and $5$ functions $h$. All their values are integers divided by $6000$. Let $q(T)$ be the sum of the $24$ products. Then $\E\,q(T)\ge0$.

\emph{Finite check.} The average of a function of $T$ does not change if the labels are permuted. So it suffices that
\begin{equation}\label{eq:finite}
\sum_{\omega\in S_5}(\Lambda+q)(T^\omega)\le0\qquad\text{for every valid table }T,
\end{equation}
where $T^\omega$ is $T$ with its labels permuted by $\omega$.
There are $582$ orientations on five vertices up to isomorphism. Together with all possible sets of triples they give $16\,643$ valid tables. The sum in \eqref{eq:finite}, multiplied by $36\,000\,000$, is an integer, and its largest value is $-916\,300$.
\end{proof}

\begin{table}[t]
\centering
\caption{The types with three labels that occur in the certificate, and the number of squares for each of them.}
\label{tab:types}
\begin{tabular}{@{}llc@{}}
\toprule
arrows among the labels $1,2,3$ & is $123$ in the table? & squares\\
\midrule
none & no & 1\\
$2\to3$ & no & 2\\
$1\to3$, $2\to3$ & yes & 2\\
$1\to3$, $3\to2$ & no & 1\\
$1\to3$, $3\to2$ & yes & 2\\
$3\to1$, $3\to2$ & no & 2\\
$1\to2$, $1\to3$, $2\to3$ & no & 4\\
$1\to2$, $2\to3$, $3\to1$ & yes & 5\\
\bottomrule
\end{tabular}
\end{table}

The values of the $24$ functions are in the supplementary file \texttt{certificate.json}, whose format is explained in the appendix. A short program, \texttt{check\_certificate.py}, verifies \eqref{eq:finite} in integer arithmetic. It takes a few seconds and uses only the standard library of Python.
The certificate was found numerically by semidefinite programming and then rounded. The argument does not depend on how it was found. The constant $13/2500$ is not optimal, which leaves room for the rounding.

If $p>5/9$ and $\theta>0$, then \eqref{eq:cert} gives
\begin{equation}\label{eq:consequences}
6J+\tfrac14\theta+\overline\Phi\le\tfrac{13}{2500},\qquad\text{and in particular }\ \theta\le\tfrac{13}{625}=0.0208 .
\end{equation}

\section{A partition that fits every vertex}\label{sec:partition}

For a partition $\pi=(V_0,V_1,V_2)$ and a vertex $v$ in the part $V_i$, let
\[
\varphi(v)=\sum_{y\in V_i,\ y\sim v}w(y),\qquad b(v)=\sum_{y\notin V_i,\ y\na v}w(y)
\]
be the inner degree and the cross defect of $v$. Then $\E\varphi=\Phi(\pi)$. We write $|V_i|$ for the weight of $V_i$.

\begin{proposition}\label{prop:partition}
Let $w$ be optimal as in Lemma~\ref{lem:opt}, and suppose $p>5/9$ and $\theta>0$. Then there are a partition $(V_0,V_1,V_2)$ and a row of Table~\ref{tab:const} such that
\begin{equation}\label{eq:fit}
\bigl||V_i|-\tfrac13\bigr|\le\varepsilon\ \ (i=0,1,2)\qquad\text{and}\qquad \varphi(v)+b(v)\le t\ \text{ whenever }w(v)>0 .
\end{equation}
\end{proposition}

\begin{table}[t]
\centering
\caption{Two sets of constants. Here $m=\frac13-\varepsilon$, $c=\frac13-\frac\kappa2$, $c'=\frac13+\frac\kappa2-\varepsilon$ and $E=R^2+\eta$. The entries above the second rule are exact. The decimals below it are rounded, and all inequalities hold for the exact values.}
\label{tab:const}
\begin{tabular}{@{}lcc@{}}
\toprule
& $0<\theta\le\frac{26}{3125}$ & $\frac{26}{3125}<\theta\le\frac{13}{625}$\\
\midrule
bound for $J$ & $13/15000$ & $13/25000$\\
bound for $\overline\Phi$ & $13/2500$ & $39/12500$\\
$\eta$ & $79/10000$ & $121/25000$\\
$\kappa$ & $11/200$ & $19/500$\\
$R^2\le$ & $3561/100000$ & $677/25000$\\
$\varepsilon$ & $13/125$ & $131/1000$\\
$t$ & $107/1000$ & $91/1000$\\
$\beta=\min(c,c')$ & $1541/6000$ & $83/375$\\
\midrule
$\eta(\frac23-\theta)\ge$ & $0.0052009$ & $0.0031259$\\
$\varepsilon^2$ and $\frac23(\theta+\eta)\le$ & $0.010816$, $0.010814$ & $0.017161$, $0.017094$\\
$m$ and $2t$ & $0.229333$, $0.214$ & $0.202333$, $0.182$\\
$E$ & $0.043510$ & $0.031920$\\
$mc-\frac14m^2$ & $0.056989$ & $0.053365$\\
$mc'-\frac14m^2$ & $0.045752$ & $0.034548$\\
$m\beta$ & $0.058900$ & $0.044783$\\
$2\beta t-t^2$ & $0.043513$ & $0.032002$\\
$1-3t-\frac92\varepsilon$ & $0.2110$ & $0.1375$\\
\bottomrule
\end{tabular}
\end{table}

The bounds for $J$ and $\overline\Phi$ in Table~\ref{tab:const} follow from \eqref{eq:consequences}, and the bound for $R^2$ then follows from its definition. We need two lemmas.

\begin{lemma}\label{lem:Cv}
Let $\pi=(V_0,V_1,V_2)$ be a partition, and let $n_i$ be the mass of the vertices in $V_i$ that are not adjacent to $v$. Then $2C(v)\ge2\sum_i n_i(|V_i|-n_i)-\Phi(\pi)$.
\end{lemma}

\begin{proof}
The pairs $(y,z)$ in the same part with $y\na v$ and $z\sim v$ have mass $\sum_i n_i(|V_i|-n_i)$. Such a pair contributes to $C(v)$ unless $y\sim z$. The ordered pairs $(y,z)$ in the same part with $y\sim z$ have mass $\Phi(\pi)$. At most half of this mass has $y\na v$ and $z\sim v$, since exchanging $y$ and $z$ gives another such
pair with the roles reversed.
\end{proof}

\begin{lemma}\label{lem:classify}
Let $m,c,c',\beta,t,E>0$ with $\beta\le\min(c,c')$ and
\[
E<mc-\tfrac14m^2,\qquad E<mc'-\tfrac14m^2,\qquad E\le m\beta,\qquad E<2\beta t-t^2 .
\]
Let $0\le n_i\le a_i$ for $i=0,1,2$, where $a_i\ge m$ and $a_i+a_j\ge c+c'$ for $i\ne j$. If
\begin{equation}\label{eq:classhyp}
2\sum_i n_i(a_i-n_i)+\Bigl(\sum_i n_i-c\Bigr)^2\le E,
\end{equation}
then there is an $i$ with $(a_i-n_i)+\sum_{j\ne i}n_j\le t$.
\end{lemma}

\begin{proof}
Let $s=n_0+n_1+n_2$. We use that $2n_i(a_i-n_i)\ge a_in_i\ge mn_i$ if $n_i\le a_i/2$, and $2n_i(a_i-n_i)\ge m(a_i-n_i)$ if $n_i\ge a_i/2$.

If $n_i\le a_i/2$ for all $i$, the left side of \eqref{eq:classhyp} is at least $ms+(s-c)^2\ge mc-\frac14m^2$, a contradiction.

If $n_i>a_i/2$ for two indices, say $0$ and $1$, then $(a_0-n_0)+(a_1-n_1)\ge c+c'-s$. So the left side is at least $m(c+c'-s)+(s-c)^2\ge mc'-\frac14m^2$, a contradiction.

It remains that $n_i>a_i/2$ for exactly one index, say $i=0$. Let $d=a_0-n_0$, $r=n_1+n_2$ and $u=d+r$. The left side of \eqref{eq:classhyp} is at least $mu$, so $u\le E/m\le\beta$. For $j=1,2$ we have $a_j\ge c+c'-a_0$. Using this and $n_1^2+n_2^2\le r^2$ we find that the left side is at least
\begin{multline*}
2(a_0-d)d+2(c+c'-a_0)r-2r^2+(a_0-c+r-d)^2\\
=(a_0-c)^2+2cd+2c'r-(d+r)^2\ \ge\ 2\beta u-u^2 .
\end{multline*}
The function $2\beta u-u^2$ increases on $[0,\beta]$. If $u>t$, then $E\ge2\beta u-u^2>2\beta t-t^2$, a contradiction. So $u\le t$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:partition}]
Use the row of Table~\ref{tab:const} that corresponds to $\theta$. Two random vertices are adjacent with probability $\frac23-\theta$, and $\overline\Phi\le\eta(\frac23-\theta)$. So there are $c_1\sim c_2$ with $\Phi(\pi_{c_1c_2})\le\eta$.
Let $\pi=(V_0,V_1,V_2)$ be a partition into three parts for which $\Phi(\pi)$ is minimal. Then $\Phi(\pi)\le\eta$.

\emph{Sizes.} Write $|V_i|=\frac13+e_i$. Since $\nu(v)=|V_i|-\varphi(v)+b(v)$ for $v\in V_i$, we have $\E\nu=\sum_i|V_i|^2-\Phi(\pi)+\E b$. Hence $\sum_ie_i^2=\theta+\Phi(\pi)-\E b\le\theta+\eta$. Since $\sum_ie_i=0$, it follows that $e_i^2\le\frac23(\theta+\eta)\le\varepsilon^2$.
In particular $|V_i|\ge m$ and $|V_i|+|V_j|\ge\frac23-\varepsilon=c+c'$ for $i\ne j$.

\emph{Vertices.} Let $w(v)>0$. By Lemma~\ref{lem:opt} we have $L(v)\ge p>\frac59$. Define $n_i$ as in Lemma~\ref{lem:Cv}. Since $\nu(v)=\sum_in_i$, Lemmas~\ref{lem:point} and~\ref{lem:Cv} give \eqref{eq:classhyp} with $a_i=|V_i|$ and $E=R^2+\eta$. By Lemma~\ref{lem:classify} there is an $i$ with
$(|V_i|-n_i)+\sum_{j\ne i}n_j\le t$. If $v\in V_i$, this sum is $\varphi(v)+b(v)$, and we are done. Suppose that $v\in V_j$ with $j\ne i$. The mass of neighbours of $v$ in $V_i$ is $|V_i|-n_i\le t$, and in $V_j$ it is $|V_j|-n_j\ge m-t>t$. So moving $v$ to $V_i$ decreases the inner mass, which contradicts
the choice of $\pi$.
\end{proof}

\section{The density near a tripartition}\label{sec:near}

\begin{lemma}\label{lem:near}
Let $(V_0,V_1,V_2)$ be a partition with $\varphi(v)+b(v)\le t$ whenever $w(v)>0$. Write $|V_i|=\frac13+e_i$, and let $B_{ij}$ be the mass of the ordered pairs of non-adjacent vertices with one vertex in $V_i$ and the other in $V_j$. Then
\begin{multline*}
p-\tfrac59\le-3e_0e_1e_2-(1-3t)\,\E\varphi\\
-\sum_{i<j}B_{ij}\bigl(3|V_i|+3|V_j|-1-3t\bigr)-3J-6D .
\end{multline*}
\end{lemma}

\begin{proof}
For a vertex $x$ let $a(x)$ be the weight of its part. We first bound $\tau$, which is the mass of the $(x,y,z)$ with $x\na y$, $x\na z$ and $y\sim z$.

Consider such $(x,y,z)$ with all three vertices in one part. The triples in one part with $y\sim z$ have mass $\E\,a\varphi$. Those with $x\sim y$ have mass at most $\E\varphi^2$, since $x$ and $z$ are then inner neighbours of $y$. The same holds for $x\sim z$. This gives a contribution of at least $\E\,a\varphi-2\,\E\varphi^2$.

Next consider $(x,y,z)$ with $x$ and $z$ in one part and $y$ in another part. Those with $x\na y$ have mass $\E\,ab$. Among them, those with $x\sim z$ have mass at most $\E\,b\varphi$, and those with $y\na z$ have mass at most $\E\,b^2$, since $x$ and $z$ are then non-neighbours of $y$ in other parts. This gives at least $\E\,ab-\E\,b\varphi-\E\,b^2$. Exchanging $y$ and $z$ gives the same contribution again. Altogether
\[
\tau\ge\E\,a\varphi-2\,\E\varphi^2+2\bigl(\E\,ab-\E\,b\varphi-\E\,b^2\bigr).
\]
Insert this and $\nu=a-\varphi+b$ into Lemma~\ref{lem:count}. The terms with $a\varphi$ cancel, and we get
\[
p\le\tfrac13+\E(a-a^2)-\E\varphi+\E\,b-6\,\E\,ab+3\,\E(\varphi+b)^2-3J-6D .
\]
By assumption $\E(\varphi+b)^2\le t\,\E(\varphi+b)$. Further,
\[
\E(a-a^2)=\sum_i|V_i|^2-\sum_i|V_i|^3=\tfrac29-3e_0e_1e_2,
\]
because $\sum e_i=0$ and $\sum e_i^3=3e_0e_1e_2$. Finally $\E\,b\,(1+3t-6a)=\sum_{i<j}B_{ij}(1+3t-3|V_i|-3|V_j|)$.
\end{proof}

If all parts have weight $\frac13$ and $t$ is small, Lemma~\ref{lem:near} gives $p\le\frac59$. In general, let $V_0$ be a smallest part and write $|V_0|=\frac13-\delta$ with $\delta\ge0$. Then $e_1+e_2=\delta$ and
\begin{equation}\label{eq:cubic}
-3e_0e_1e_2=3\delta e_1e_2\le\tfrac34\delta^3 .
\end{equation}
We have to show that $3J+6D$ and the other terms make up for this.

\section{An inequality for bipartite tournaments}\label{sec:deletion}

Let $U$ be a finite set that is split into two sides $X$ and $Y$, and let $w(u)\ge0$ be weights, not necessarily of total weight $1$. Between any $x\in X$ and $y\in Y$ there is exactly one arrow. Some of these pairs are marked as \emph{missing}. Some pairs of distinct vertices on the same side are marked as \emph{inner}. Every directed path $x\to y\to z$ has a cost $c(x,y,z)\in[0,1]$. We assume:
\begin{quote}
\hypertarget{star}{$(\ast)$} if $x\to y\to z\to v\to x$ is a directed 4-cycle, none of its four arrows is missing, and neither $\{x,z\}$ nor $\{y,v\}$ is inner, then
$c(x,y,z)+c(y,z,v)+c(z,v,x)+c(v,x,y)\ge1$.
\end{quote}
Let $d(u)$ be the weight of the out-neighbours of $u$, let $s(u)=\max(0,1-d(u))$, and let
\[
\begin{aligned}
\cF(w)={}&\sum_uw(u)s(u)^2+2\sum_{x\to y\to z}w(x)w(y)w(z)c(x,y,z)\\
&+\sum_{(u,v)\text{ inner}}w(u)w(v)+\sum_{(u,v)\text{ missing}}w(u)w(v),
\end{aligned}
\]
where the last two sums are over ordered pairs.

\begin{lemma}\label{lem:deletion}
If $w(X)\ge\frac12$ and $w(Y)\ge\frac12$, then $\cF(w)\ge\frac13$.
\end{lemma}

For a side $Z\in\{X,Y\}$ we use the abbreviations
\[
P_Z=\sum_{u\in Z}w(u)s(u),\qquad Q_Z=\sum_{u\in Z}w(u)s(u)^2,
\]
$T_Z$ for the sum of $w(x)w(y)w(z)c(x,y,z)$ over the paths with both ends in $Z$, $I_Z$ for the sum over the ordered inner pairs in $Z$, and $K$ for the sum of $w(x)w(y)$ over the missing pairs, each counted once. Then
\begin{equation}\label{eq:split}
\cF=Q_X+Q_Y+2T_X+2T_Y+I_X+I_Y+2K .
\end{equation}
For a vertex $u$, let $\varphi(u)$ and $\mu(u)$ be the weights of its inner and of its missing partners, let $\inc(u)=\sum_{v\to u}w(v)s(v)$, and let $\gamma(u)$ be the cost of the paths through $u$, that is, the sum of $c$ times the product of the other two weights over all paths that contain $u$.

\begin{proof}[Proof of Lemma~\ref{lem:deletion}]
Suppose that $\cF(w_0)<\frac13$ for some weights $w_0$ with $w_0(X),w_0(Y)\ge\frac12$.

\medskip\noindent\textbf{Step 1: a minimizer.}
Let $W_0=w_0(U)$, and choose $\varepsilon_0>0$ with $\cF(w_0)+\varepsilon_0W_0<\frac13$. Let $w$ minimize $\cF(w)+\varepsilon_0w(U)$ over all weights with $0\le w(u)\le1+W_0$ and $w(X),w(Y)\ge\frac12$. Then
\begin{equation}\label{eq:small}
\cF(w)+\varepsilon_0w(U)<\tfrac13 .
\end{equation}
We claim that for every $u$ with $w(u)>0$
\begin{equation}\label{eq:stat}
s(u)^2+2\gamma(u)+2\varphi(u)+2\mu(u)+\varepsilon_0=2\inc(u).
\end{equation}
The function $\cF$ is continuously differentiable, and its partial derivative with respect to $w(u)$ is $s(u)^2+2\gamma(u)+2\varphi(u)+2\mu(u)-2\inc(u)$. So \eqref{eq:stat} says that the partial derivative of $\cF+\varepsilon_0w(U)$ vanishes. This holds if $w(u)$ can be moved in both directions.

First, both sides have weight more than $\frac12$. To see this, note that $s^2\ge s-\frac14\ge\frac34-d$ and $\sum_uw(u)d(u)=w(X)w(Y)$. So $\cF(w)\ge\frac34(w(X)+w(Y))-w(X)w(Y)$. If one side has weight $\frac12$, the right side is at least $\frac38+\frac14\cdot\frac12=\frac12$, a contradiction. Second, $w(u)<1+W_0$. Otherwise every $v\to u$ has
$d(v)\ge w(u)\ge1$ and $s(v)=0$. Then $\inc(u)=0$ and the partial derivative is at least $\varepsilon_0>0$, so $w(u)$ could be decreased. This proves \eqref{eq:stat}.

\medskip\noindent\textbf{Step 2: the pivot inequality.}
Let $x$ be a vertex with $t=d(x)\le1$. By symmetry let $x\in X$. For $z\in X$ let $\rho(z)=\max(0,1+t-d(z))$. We claim that
\begin{equation}\label{eq:pivot}
t+\inc(x)\le P_Y+\gamma(x)+\varphi(x)+\mu(x)+T_Y+\tfrac12I_Y+K+\tfrac14\sum_{z\in X}w(z)\rho(z)^2 .
\end{equation}

Let $g(y)=1/\max(1,d(y))$. Then $g(y)\le1$ and $g(y)d(y)=1-s(y)$. For $z\in X$ let
\[
f(z)=\sum_{y}w(y)g(y)\bigl(1-c(x,y,z)\bigr),
\]
where the sum is over the $y$ with $x\to y\to z$ for which neither arrow is missing. Since $\sum_{x\to y}w(y)=t$, we have $f(z)\le t\le1$ and $\sum_zw(z)f(z)\le t\le1$. Let $\mu^+(u)$ and $\mu^-(u)$ be the weights of the $v$ such that the pair is missing and $u\to v$, respectively $v\to u$.

\emph{(a) Supply.} We have
\begin{equation}\label{eq:supply}
t\le\sum_{z}w(z)f(z)+\sum_{x\to y}w(y)s(y)+\gamma_1(x)+\mu^+(x)+K',
\end{equation}
where $\gamma_1(x)$ is the cost of the paths that start at $x$, and $K'$ is the sum of $w(y)w(z)$ over the paths $x\to y\to z$ for which $yz$ is missing. Indeed, let $x\to y$. If $xy$ is missing, then $w(y)$ is counted in $\mu^+(x)$. Otherwise write $1=s(y)+\sum_{z:\,y\to z}w(z)g(y)$ and use
$g(y)\le g(y)(1-c(x,y,z))+c(x,y,z)$ if $yz$ is not missing, and $g(y)\le1$ if it is.

\emph{(b) Return.} For $z\in X$ let $r(z)$ be the weight of the $v$ with $z\to v\to x$ such that neither arrow is missing. Then
\begin{equation}\label{eq:return}
r(z)\ge f(z)+d(z)-t-\mu^-(x)-\mu^+(z).
\end{equation}
For every $v\in Y$ we have $\ind{z\to v\to x}-\ind{x\to v\to z}=\ind{z\to v}-\ind{x\to v}$, because each pair has exactly one direction. So the weight of the $v$ with $z\to v\to x$ equals $d(z)-t$ plus the weight of the $v$ with $x\to v\to z$, and the latter is at least $f(z)$. At most $\mu^-(x)+\mu^+(z)$ is lost because of missing arrows.

\emph{(c) Cycles.} Let $X'$ be the set of the $z\in X$ for which $\{x,z\}$ is not inner. Then
\begin{equation}\label{eq:cycles}
\sum_{z\in X'}w(z)f(z)r(z)\le T_Y+\gamma_2(x)+\gamma_3(x)+\tfrac12I_Y,
\end{equation}
where $\gamma_2(x)$ and $\gamma_3(x)$ are the costs of the paths with $x$ in the middle and at the end. The left side is a sum over the 4-cycles $x\to y\to z\to v\to x$ without missing arrows and with $z\in X'$, of the terms $w(z)w(y)w(v)g(y)(1-c(x,y,z))$. By \hyperlink{star}{$(\ast)$} either $\{y,v\}$ is inner, or $1-c(x,y,z)\le c(y,z,v)+c(z,v,x)+c(v,x,y)$.
We bound the four resulting sums. For fixed $y$ and $v$ we have $\sum_{z:\,y\to z}w(z)g(y)\le1$. So the terms with $\{y,v\}$ inner sum to at most $\sum w(y)w(v)$ over inner pairs with $x\to y$ and $v\to x$. This is at most $\frac12I_Y$, since $(y,v)$ and $(v,y)$ do not both satisfy these conditions. In the same way the terms with $c(v,x,y)$ sum to at most $\gamma_2(x)$. The terms with $c(y,z,v)$ sum
to at most $T_Y$, since $g\le1$. For the terms with $c(z,v,x)$ we use $\sum_{y:\,x\to y}w(y)g(y)\le t\le1$ and get at most $\gamma_3(x)$.

\emph{(d) Combination.} Let $z\in X'$. Multiply \eqref{eq:return} by $f(z)$ and use $f(z)\le1$. This gives
\begin{align*}
f(z)&\le f(z)r(z)+f(z)\bigl(1+t-d(z)-f(z)\bigr)+f(z)\mu^-(x)+\mu^+(z)\\
&\le f(z)r(z)+\tfrac14\rho(z)^2+f(z)\mu^-(x)+\mu^+(z).
\end{align*}
For $z\in X\setminus X'$ use $f(z)\le1$. These $z$ have total weight $\varphi(x)$. Summing over $z$ we obtain
\begin{multline*}
\sum_zw(z)f(z)\le\varphi(x)+\sum_{z\in X'}w(z)f(z)r(z)\\
+\tfrac14\sum_{z\in X}w(z)\rho(z)^2+\mu^-(x)+\sum_{z\in X}w(z)\mu^+(z).
\end{multline*}
Insert this and \eqref{eq:cycles} into \eqref{eq:supply} and add $\inc(x)$. Every $y\in Y$ satisfies exactly one of $x\to y$ and $y\to x$, so $\sum_{x\to y}w(y)s(y)+\inc(x)=P_Y$. Further $\mu^+(x)+\mu^-(x)=\mu(x)$ and $\gamma_1+\gamma_2+\gamma_3=\gamma$. The term $K'$ concerns missing pairs directed from $Y$ to $X$, and $\sum_{z\in X}w(z)\mu^+(z)$ concerns missing pairs directed from $X$ to $Y$. Together they
are at most $K$. This proves \eqref{eq:pivot}.

Now suppose in addition that $w(x)>0$ and $t<1$. Then $s(x)=1-t$. Multiply \eqref{eq:pivot} by $4$ and replace $2\inc(x)$ by means of \eqref{eq:stat}. The terms $\gamma(x),\varphi(x),\mu(x)$ cancel, and
\begin{equation}\label{eq:pivot2}
2+2t^2\le4\bigl(P_Y+T_Y+\tfrac12I_Y+K\bigr)+\sum_{z\in X}w(z)\rho(z)^2 .
\end{equation}

\medskip\noindent\textbf{Step 3: summation.}
Multiply \eqref{eq:stat} by $w(u)$ and sum over $u\in X$. Paths with both ends in $X$ are counted twice in $\sum_{u\in X}w(u)\gamma(u)$, and paths with both ends in $Y$ once. Moreover
\[
\sum_{u\in X}w(u)\inc(u)=\sum_{v\in Y}w(v)s(v)d(v)=P_Y-Q_Y,
\]
since $s(v)d(v)=s(v)-s(v)^2$. Hence
\[
Q_X+4T_X+2T_Y+2I_X+2K+\varepsilon_0w(X)=2P_Y-2Q_Y,
\]
and the same holds with $X$ and $Y$ exchanged. We use these two identities to replace $P_Y$ and $P_X$, and then \eqref{eq:split} and \eqref{eq:small}:
\begin{multline}\label{eq:lt2}
4\bigl(P_Y+T_Y+\tfrac12I_Y+K\bigr)+Q_X+2P_X\\
=5Q_X+5Q_Y+10T_X+12T_Y+4I_X+4I_Y+10K+\varepsilon_0\bigl(2w(X)+w(Y)\bigr)\\
\le6\bigl(\cF(w)+\varepsilon_0w(U)\bigr)<2 .
\end{multline}

\medskip\noindent\textbf{Step 4: a heavy function on each side.}
We claim that there is a function $f:X\to[0,1]$ with
\begin{equation}\label{eq:heavy}
\sum_{z\in X}w(z)f(z)>2,\qquad\sum_{z\in X}w(z)f(z)d(z)<2\sum_{z\in X}w(z)f(z)-2 .
\end{equation}
Since $w(Y)>0$, there is a $y\in Y$ with $w(y)>0$. By \eqref{eq:stat} $\inc(y)>0$, so there is an $x\to y$ with $w(x)>0$ and $s(x)>0$. Then $x\in X$, and $t=d(x)$ satisfies $0<w(y)\le t<1$. Let $f(z)=\min(1,\rho(z)/t)$. By distinguishing the cases $d(z)\le1$, $1\le d(z)\le1+t$ and $d(z)\ge1+t$ one checks that
\[
\rho(z)^2=s(z)^2+2ts(z)+t^2f(z)^2,\qquad f(z)d(z)=(1+t)f(z)-tf(z)^2-s(z).
\]
Let $M_1=\sum_{z\in X}w(z)f(z)$ and $M_2=\sum_{z\in X}w(z)f(z)^2$. The first identity, \eqref{eq:pivot2}, $t<1$ and \eqref{eq:lt2} give
\[
2+2t^2\le4\bigl(P_Y+T_Y+\tfrac12I_Y+K\bigr)+Q_X+2tP_X+t^2M_2<2+t^2M_2 .
\]
So $M_2>2$, and $M_1\ge M_2>2$ since $0\le f\le1$. The second identity gives
\begin{align*}
\sum_{z\in X}w(z)f(z)d(z)&=(1+t)M_1-tM_2-P_X\\
&=2M_1-\bigl((1-t)M_1+tM_2\bigr)-P_X<2M_1-2 .
\end{align*}
This proves \eqref{eq:heavy}. In the same way there is a function $f':Y\to[0,1]$ with the corresponding properties. Let $M_1'=\sum_{y\in Y}w(y)f'(y)$.

\medskip\noindent\textbf{Step 5: contradiction.}
Let $x\in X$ and $y\in Y$. If $x\to y$, then $f(x)f'(y)\le f(x)$, and otherwise $f(x)f'(y)\le f'(y)$. Summing over all pairs with weights we get
\[
M_1M_1'\le\sum_{x\in X}w(x)f(x)d(x)+\sum_{y\in Y}w(y)f'(y)d(y)<2M_1+2M_1'-4 .
\]
So $(M_1-2)(M_1'-2)<0$. But $M_1>2$ and $M_1'>2$.
\end{proof}

\section{Proof of Theorem~\ref{thm:weighted}}\label{sec:finish}

Suppose that some weighted model has $p>\frac59$. Keep the oriented graph and $H$, and choose weights that maximize $p$. By Corollary~\ref{cor:dense} we have $\theta>0$. By \eqref{eq:consequences} $\theta\le\frac{13}{625}$, so Proposition~\ref{prop:partition} applies. Let $(V_0,V_1,V_2)$, $\varepsilon$ and $t$ be as in that proposition. By Table~\ref{tab:const}
\begin{equation}\label{eq:margin}
1-3t-\tfrac92\varepsilon>0 .
\end{equation}
Let $V_0$ be a smallest part and $|V_0|=\frac13-\delta$. Then $0\le\delta\le\varepsilon$. Let $B_{ij}$ be as in Lemma~\ref{lem:near}, and let $\Phi_{12}$ be the mass of the ordered pairs of adjacent vertices that both lie in $V_1$ or both lie in $V_2$. So $\Phi_{12}\le\E\varphi$.

\begin{lemma}\label{lem:comp}
If $\delta>0$, then $3J+6D\ge\delta^3-6\delta\Phi_{12}-3\delta B_{12}$.
\end{lemma}

\begin{proof}
We apply Lemma~\ref{lem:deletion} with $X=V_1$, $Y=V_2$ and weights $w/\delta$. The arrows between $V_1$ and $V_2$ are those of the oriented graph. The non-adjacent pairs between $V_1$ and $V_2$ are missing, and we give them an arbitrary direction. The adjacent pairs inside $V_1$ and inside $V_2$ are inner. We put $c(x,y,z)=1$ if $x\to y\to z$ in the oriented graph, $x\na z$ and $H(x,y,z)=0$, and $c(x,y,z)=0$ for all other paths.

Condition \hyperlink{star}{$(\ast)$} holds. If neither $\{x,z\}$ nor $\{y,v\}$ is inner, then $x\na z$ and $y\na v$. If all four costs were $0$, then $H$ would be $1$ on all four triples of $x,y,z,v$, against \ref{H3}. Both sides have weight at least $(\frac13-\delta)/\delta\ge\frac12$, since $\delta\le\varepsilon<\frac29$.

Let $d$ and $s$ be defined with the weights $w/\delta$. For $u\in V_1\cup V_2$ let $\varphi^+(u)$ be the mass of the out-neighbours of $u$ in its own part. Then $\alpha(u)\le|V_0|+\varphi^+(u)+\delta d(u)$, that is,
\[
\tfrac13-\alpha(u)\ge\delta(1-d(u))-\varphi^+(u).
\]
It follows that
\begin{equation}\label{eq:outdeg}
(\delta s(u))^2\le\bigl(\tfrac13-\alpha(u)\bigr)^2+2\delta\varphi^+(u).
\end{equation}
This is clear if $s(u)=0$. If $\delta s(u)\ge\varphi^+(u)$ and $s(u)>0$, then $(\delta s(u)-\varphi^+(u))^2\le(\frac13-\alpha(u))^2$, and \eqref{eq:outdeg} follows from $s(u)\le1$. If $\delta s(u)<\varphi^+(u)$, then $(\delta s(u))^2\le\delta\varphi^+(u)$.

Multiply $\cF(w/\delta)\ge\frac13$ by $\delta^3$. By \eqref{eq:outdeg} the first sum in $\cF$ contributes at most $J+2\delta\sum_uw(u)\varphi^+(u)=J+\delta\Phi_{12}$. The costs contribute at most $2D$, the inner pairs $\delta\Phi_{12}$, and the missing pairs $\delta B_{12}$. So $\frac13\delta^3\le J+2D+2\delta\Phi_{12}+\delta B_{12}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:weighted}]
By \eqref{eq:margin}, for $j=1,2$
\[
3|V_0|+3|V_j|-1-3t\ge3\bigl(\tfrac23-\varepsilon\bigr)-1-3t=1-3\varepsilon-3t>0,
\]
and $3|V_1|+3|V_2|-1-3t=1+3\delta-3t$. If $\delta=0$, then all parts have weight $\frac13$, and Lemma~\ref{lem:near} gives $p\le\frac59$, a contradiction. Let $\delta>0$. Lemma~\ref{lem:comp} gives
\[
3J+6D\ge\tfrac34(3J+6D)\ge\tfrac34\delta^3-\tfrac92\delta\Phi_{12}-\tfrac94\delta B_{12} .
\]
Insert this and \eqref{eq:cubic} into Lemma~\ref{lem:near}. The cubic terms cancel. Since $\Phi_{12}\le\E\varphi$ and $\delta\le\varepsilon$, we get
\[
p-\tfrac59\le-\bigl(1-3t-\tfrac92\delta\bigr)\E\varphi-\bigl(1+\tfrac34\delta-3t\bigr)B_{12}-(1-3\varepsilon-3t)(B_{01}+B_{02})\le0 .
\]
This contradicts $p>\frac59$ and completes the proof.
\end{proof}

\section{Formal verification}\label{sec:formal}

Theorems~\ref{thm:main} and~\ref{thm:weighted} have been formalized in Lean~4 \cite{Lean} with the library Mathlib \cite{mathlib}. The development has about 3\,650 lines. It contains no unproved statements and no additional assumptions. Table~\ref{tab:lean} relates the results of this paper to the formal theorems.

\begin{table}[t]
\centering
\caption{Results of this paper and their formal counterparts.}
\label{tab:lean}
\begin{tabular}{@{}lll@{}}
\toprule
result & file & theorem\\
\midrule
Theorem~\ref{thm:main} & \texttt{Count} & \texttt{card\_add\_arcs\_le}\\
Theorem~\ref{thm:weighted} & \texttt{Final} & \texttt{generalized\_fdf}\\
Lemma~\ref{lem:count} & \texttt{Model} & \texttt{Model.budget}\\
Lemmas~\ref{lem:opt} and~\ref{lem:point} & \texttt{Optimum} & \texttt{exists\_optimal}, \texttt{point\_bound}\\
Proposition~\ref{prop:cert} & \texttt{Cert}, \texttt{Check} & \texttt{cert\_avg}, \texttt{good\_of\_check}\\
Lemmas~\ref{lem:Cv} and~\ref{lem:classify} & \texttt{Classify} & \texttt{Cv\_ge}, \texttt{classify}\\
Proposition~\ref{prop:partition} & \texttt{Classify} & \texttt{of\_partition}\\
Lemma~\ref{lem:near} & \texttt{Near} & \texttt{Model.main\_ineq}\\
Lemma~\ref{lem:deletion} & \texttt{Deletion} & \texttt{Board.deletion}\\
Lemma~\ref{lem:comp} & \texttt{Finish} & \texttt{Model.compensate}\\
\bottomrule
\end{tabular}
\end{table}

Two points matter for the trust in this verification. First, a reader has to check that the formal statement \texttt{card\_add\_arcs\_le} says the same as Theorem~\ref{thm:main}. It is stated for an arbitrary finite vertex set, a relation without opposite arrows, and a finite set of three-element sets, and it uses no definitions beyond Mathlib. Second, the finite check \eqref{eq:finite} is
run by compiled code through the command \texttt{native\_decide}. For this step one has to trust the Lean compiler in addition to the Lean kernel. All other steps are checked by the kernel and use only the three standard axioms of Lean. The Python program mentioned in Section~\ref{sec:cert} is an independent implementation of the same check.

\section{Concluding remarks}\label{sec:concluding}

\textbf{The exact maximum.} For the original construction, without deletions, Huang \cite{Huang} determined the maximum number of triples for every $N$. Corollary~\ref{cor:exact} gives the corresponding result in the generalized problem for $N=3m$ when $\Gamma$ has at least $N^2/3$ arrows.

\begin{problem}
Is $|\cS|\le m^2(5m-3)/2$ for every oriented graph with $N=3m$ vertices and every tetrahedron-free family $\cS$ of admissible triples?
\end{problem}

An exhaustive search confirms this for $N=6$; the program \texttt{small\_cases.py} is among the supplementary files. In general, if $\Gamma$ has $A<N^2/3$ arrows, then \eqref{eq:main} exceeds the conjectured value by $\frac12\bigl(\frac{N^2}3-A\bigr)$.

\textbf{The constant in Lemma~\ref{lem:deletion}.} We do not know the best constant. Any constant above $\frac14$ compensates the cubic term in \eqref{eq:cubic} with some room for the other terms. The value $\frac13$ comes from the factor $6$ in \eqref{eq:lt2}, and we made no attempt to improve it.

\textbf{Tur\'an's problem.} A tetrahedron-free 3-graph that is not described by an orientation is not covered by Theorem~\ref{thm:main}. We do not know a reduction of the general case to oriented graphs, even approximately. It would be interesting to find natural conditions on a tetrahedron-free 3-graph under which such an orientation exists.

\appendix
\section{Format of the certificate}

The file \texttt{certificate.json} contains the integers \texttt{Dn} $=36\,000\,000$, \texttt{cH} $=260\,640\,486$ and \texttt{uN} $=187\,200$. So $\lambda=\texttt{cH}/\texttt{Dn}$ and $\frac{13}{2500}=\texttt{uN}/\texttt{Dn}$. For labels $i<j$ let $a_{ij}$ be $0$ if $i\na j$, $1$ if $i\to j$ and $2$ if $j\to i$. Let $h_{ijk}$ be $1$ if $ijk$ belongs to the table and $0$ otherwise.

The entry \texttt{R1} is a list of five vectors of length $54$. They are the functions $h$ of Section~\ref{sec:cert}. The value for the labels $1,i,j$ is at position $2(9a_{1i}+3a_{1j}+a_{ij})+h_{1ij}$.

The entry \texttt{R3} assigns to a type a list of vectors of length $216$. They are the functions $g$. The type of the labels $1,2,3$ has the number $2(9a_{12}+3a_{13}+a_{23})+h_{123}$. The value for a further label $j$ is at position $8(9a_{1j}+3a_{2j}+a_{3j})+4h_{12j}+2h_{13j}+h_{23j}$.

All positions are counted from $0$. The entries are integers. The values of the functions are these integers divided by $6000=\sqrt{\texttt{Dn}}$.

\enlargethispage{1\baselineskip}
\section*{Data availability}
The certificate, the program that checks it and the Lean project are available at \url{https://github.com/royliu-research/generalized-fdf}.

\section*{Use of generative AI}
The author chose the problem and direction. Astra 6.3 Ultra aided early research, suggested proof ideas and independently reviewed the argument. Claude (Anthropic) helped develop the proof, compute the certificate, write the checker and Lean formalization, and draft the paper.

\end{document}